\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,65,110}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Jeffery Kline},pdftitle={The sharp threshold for nuclear-norm completion of strongly incoherent matrices}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}

\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Diag}{\operatorname{Diag}}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\mc}{\mathcal C}

\newcommand{\pTr}{\mathcal T}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\av}[1]{\left|#1\right|_2}
\newcommand{\op}{\mathrm{op}}

\title{\vspace{-2em}\bfseries The sharp threshold for nuclear-norm completion of strongly incoherent matrices}
\author{Jeffery Kline}
\date{December 25, 2026\\[3pt]\small Version 1.0.0\quad\href{https://doi.org/10.5281/zenodo.25633180}{doi:10.5281/zenodo.25633180}\\[2pt]First public release and DOI: December 25, 2026 (UTC)}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\begin{document}
\maketitle
\begin{abstract}
Nuclear-norm minimization is a standard convex method for filling in the missing entries of a low-rank matrix. Candès and Tao proved in 2009 that it recovers a matrix with a small strong incoherence parameter from a random sample of entries whose size is within logarithmic factors of the minimum. When the rank is proportional to the dimension, we find the exact limiting fraction of entries that this method needs for such matrices. It equals the threshold that Amelunxen, Lotz, McCoy and Tropp found for Gaussian measurements.

Let $X$ be a fixed real $n\times n$ matrix of rank $k$, with $k/n\to a\in(0,1)$, that satisfies Candès and Tao's conditions with parameter $n^{o(1)}$. Roughly, its row and column spaces are spread evenly over the coordinates and are not aligned with each other at any single entry. Observe a uniformly random fraction $b$ of its entries. With probability tending to one, $X$ is the unique minimizer if $b$ is above the Gaussian threshold $b_1(a)$, and $X$ is not a minimizer if $b$ is below it. At half rank the threshold is about 90.5\% of the entries.

Kline recently proved this for matrices whose sets of left and right singular vectors are independent and uniformly random. Here the matrix is fixed and only the sample is random. The main new step is a weighted estimate for the inverse of a random linear system. It lets us turn an approximate certificate of optimality into an exact one, although the certificate and the system depend on the same sample. The proof also uses a recent spectral-edge theorem of Blanchi. We also find the limit of the least operator norm of the normal part in the dual certificate equations, which crosses one at the recovery threshold. Several deterministic steps of the proof, including the criterion for unique recovery, are formalized in Lean~4.
\end{abstract}
\section{The recovery problem}
Cand\`es and Recht \cite{CR} showed that a low-rank matrix whose singular vectors are spread out can be recovered exactly, with high probability, from a large enough random subset of its entries by minimizing the nuclear norm. Cand\`es and Tao \cite{CT} brought the sample size within logarithmic factors of the minimum for matrices whose strong incoherence parameter is at most polylogarithmic in $n$. When the rank is proportional to the dimension, these sample sizes exceed the number of entries, and the guarantees say nothing.

For Gaussian measurements the proportional regime is understood exactly. Amelunxen, Lotz, McCoy and Tropp \cite{ALMT} located the phase transition of nuclear-norm recovery, and Oymak and Tropp \cite{OT} carried it over to measurement matrices with independent, symmetric, standardized entries of bounded moments. Dudeja, Sen and Lu \cite{DSL} proved universality for linear regression with a separable convex penalty under spectral and entrywise conditions on a nearly deterministic matrix whose columns have random signs. Observing single entries of a matrix is a measurement of neither kind. Donoho, Gavish and Montanari wrote that entrywise measurements lead to ``a phase transition at a different location'' \cite[p.~12]{DGM}, citing simulations of Tanner and Wei \cite{TW} in which, at $n=80$, nuclear-norm minimization recovered lower ranks from random entries than from Gaussian measurements. Kline \cite[Theorems 1 and 2]{MC} proved that the limiting threshold is nevertheless the Gaussian one when the left and right singular frames are independent and uniformly random.

We prove the same for each fixed sequence of matrices of proportional rank that satisfies the strong incoherence conditions of Cand\`es and Tao with parameter $n^{o(1)}$. Only the sample is random. The result includes structured examples, among them matrices whose left and right singular spaces coincide. It concerns the limit and does not bound the distance from it at a given $n$.

Fix a sequence $X=U\Sigma V^\top\in\R^{n\times n}$, where $U,V$ are orthonormal $k$-frames, $\Sigma$ is positive diagonal, and $a_n=k/n\to a\in(0,1)$. Write $S=UV^\top$. Assume
\begin{equation}\label{eq:si}
\max\{\norm{UU^\top-a_nI}_{\max},\norm{VV^\top-a_nI}_{\max},
\norm{S}_{\max}\}\le n^{-1/2+o(1)}.
\end{equation}
Here $\|\cdot\|_{\max}$ is the largest absolute entry. Cand\`es and Tao introduced this family in 2009 under the name \emph{strong incoherence} \cite[conditions A1 and A2]{CT}. Their square-matrix bound is $\mu\sqrt{k}/n$ on the three quantities. Thus \eqref{eq:si} is exactly their condition with $\mu=n^{o(1)}$ in this regime. The first two bounds control the leverage scores and off-diagonal correlations in each singular space. The third controls how the two spaces are paired. All three quantities are independent of the choice of singular bases.

Observe $\Omega$, a uniform subset of $m$ entries with $m/n^2\to b\in(0,1)$, or sample entries independently with probability $b$. Given the locations and values, minimize $\|Y\|_*$ subject to $Y_{ij}=X_{ij}$ on $\Omega$, where $\|\cdot\|_*$ is the sum of singular values. No frames or spectrum are supplied. Let $T$ have density $\sqrt{4-x^2}/\pi$ on $[0,2]$. For $c>0$ put
\begin{equation}\label{eq:curve}
 b_c(a)=a(2-a)+\min_{t\ge0}
 \left\{a(1-a)t^2/c^2+(1-a)^2\E(T-t)_+^2\right\}.
\end{equation}
The curve $b_1$ is the asymptotic Gaussian nuclear-norm threshold \cite{ALMT,MC}. At half rank it is about $90.5\%$ observed.

\begin{theorem}[Recovery]\label{th:main}
Under \eqref{eq:si}, if $b>b_1(a)$, with probability tending to one the unique minimizer is $X$. If $b<b_1(a)$, with probability tending to one $X$ is not a minimizer.
\end{theorem}
The quantifier is for each sequence fixed before sampling. A common mask working for all targets simultaneously is not asserted. No conclusion is made at the critical point.

Write $P=I-UU^\top$, $Q=I-VV^\top$, and $B(Y)=PYQ$. Call matrices in the range of $B$ normal. Use $\|\cdot\|$ for operator norm and $\av{Y}=\|Y\|_F/\sqrt n$. Write $M$ for projection onto the \emph{missing} entries. Set
\[
 \mc=\inf\{\|Z\|: BZ=Z,\ M(S+Z)=0\},\qquad \inf\varnothing=+\infty.
\]
\begin{theorem}[Certificate norm]\label{th:cert}
Under the same assumptions, if $a(2-a)<b<1$, then $\mc$ converges in probability to the unique $c>0$ such that $b_c(a)=b$. For $b\le a(2-a)$ it tends to infinity in probability.
\end{theorem}
The proof treats both sides of every fixed $b_c$. The vanishing of the least squared residual above the curve is only an intermediate conclusion. It permits error on a few rows large enough to spoil exact feasibility.

\subsection{Scope and comparison}
\begin{center}\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}p{.48\linewidth}p{.46\linewidth}@{}}
\toprule
Family & Covered by \eqref{eq:si}?\\ \midrule
Independent Haar singular frames & Yes, with high probability\\
Arbitrary positive spectra & Yes, on admissible frames\\
Unbounded condition numbers & Yes, for noiseless data in exact arithmetic\\
Walsh and real Fourier constructions & Some, with the choices below\\
Symmetric indefinite targets & Some, even with identical singular spaces\\
Positive semidefinite targets of proportional rank & No\\
Spaces concentrated on single coordinates & No\\
All targets with bounded leverage scores & No\\
\bottomrule
\end{tabular}
\end{center}
Start with a real orthogonal basis with entries bounded by $C/\sqrt n$, such as a normalized Walsh or real Fourier basis. Take a uniform subset of $k$ columns to form $W$. A tail bound for sampling without replacement and a union bound give $\|WW^\top-a_n I\|_{\max}=O(\sqrt{\log n/n})$ with high probability. Indeed each sum samples products bounded by $C^2/n$ and the mean is $a_n I$ entrywise. Independent diagonal signs $D$ give the same bound on $\|WDW^\top\|_{\max}$ by the sign tail bound. Fix any successful choices with both signs before drawing $\Omega$. Then $U=W$, $V=WD$ give admissible symmetric indefinite examples for arbitrary positive singular values. This relative orientation has probability zero under independent Haar sampling. Appendix~\ref{app:example} gives an explicit family.

For a positive semidefinite target, $S$ is a projection of trace $k$, so its maximum diagonal entry is at least $a_n$. Chen \cite{Chen} explains why joint incoherence can be removed from classical low-rank guarantees. The alignment example in \cite[Section 1]{MC} uses random spaces paired at a single entry. The following deterministic version gives failure with probability tending to one if A2 is simply dropped. Take $J=WW^\top$ of rank $3n/4$ from a Walsh subset as above. It satisfies A1 with constant diagonal $3/4$. If $(i,i)$ is missing, for $0<t<1$
\[
 \|J-t e_i e_i^\top\|_*=3n/4-1+\sqrt{1-t+t^2}<\|J\|_*.
\]
The block on the span of $Je_i,(I-J)e_i$ has trace $1-t$ and determinant $-t/4$. The other eigenvalues are unchanged. With high probability a diagonal entry is missing at every fixed observed fraction below one, including $99\%$. This shows why some alignment control matters. It does not prove necessity of the precise scale in A2.

\begin{center}\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}p{.31\linewidth}p{.63\linewidth}@{}}
\toprule
Result & Sampling guarantee\\ \midrule
Cand\`es--Tao \cite[Thm.~1.2]{CT} & Sufficient bound $C\mu^2 n k\log^6 n$, vacuous at proportional rank\\
Kline \cite[Thms.~1--2]{MC} & Sharp Gaussian threshold with independent Haar frames\\
Theorems~\ref{th:main}--\ref{th:cert} & Same curve for each fixed strongly incoherent sequence with $\mu=n^{o(1)}$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Relation to fixed-target bounds.}
Hariri \cite[Theorem 1.1]{Hariri} and Yan et al.\ \cite[Theorem 1 and Remark 2]{Yan} obtain order $\mu_0 n k\log(2n)$ under ordinary leverage-score incoherence with parameter $\mu_0\ge1$. At proportional rank the Bernoulli lower bound on the sampling probability in the former exceeds one, and the capped bound in the latter requires full observation. Both works already treat fixed targets. The distinction here is a sharp constant at proportional rank under the stronger condition \eqref{eq:si}. The curve \eqref{eq:curve} and its inverse in Theorem~\ref{th:cert} were obtained for independent Haar frames in \cite{MC}. The new assertion concerns each fixed choice of both spaces and their pairing.

\paragraph{Open questions.}
The following are not settled here. How small must the entries of $S$ be for the Gaussian threshold to hold? The projection example above shows that some control is needed, and Theorem~\ref{th:main} shows that $n^{-1/2+o(1)}$ is enough together with the first two bounds. Does the threshold persist at proportional rank when the entry bounds in \eqref{eq:si} are weakened by a fixed power of $n$? Does the sharp constant persist at smaller rank, for bounded $\mu$, when $k/n\to0$ and $k\to\infty$? Some restriction of each kind is needed. For $k$ dividing $n$, take $k$ equal diagonal blocks of ones, with zeros elsewhere. This matrix has rank $k$ and satisfies the conditions of Cand\`es and Tao with $\mu=\sqrt k$, and $n^2b_1(k/n)\le6nk$. Let $k/n\to0$ and fix $C$. With probability tending to one, $Cnk$ random entries miss every nonzero entry of some row, and setting that row to zero lowers the nuclear norm. For $k=1$ this is the all-ones matrix, with $\mu=1$. As $k$ grows, $\mu=\sqrt k$ is unbounded. What happens at the critical fraction $b=b_1(a)$, and how wide is the transition at finite $n$? We treat square real matrices and exact observations. Rectangular matrices, noisy entries, and versions for fixed frames of the results in \cite{MC} on other invariant norms and on a modified objective are outside our scope.

\subsection{How the proof works}
The fixed computations in \cite[Sections 2--3]{MC} have a deterministic counterpart. A reduction of labelled paths replaces integration over the singular frames. Coloring the vertices gives bounded operator norms for a special class of polynomial approximations. This yields a normal matrix of strictly feasible norm whose residual is small on average.

To correct it we keep an independent random fraction of the original erasures, as in \cite[Section 4]{MC}. There an independent rotation in the nonzero singular space controls the variance of the correction. Such a rotation changes the present target. Here we estimate the interpolation map itself. For deterministic squared weights, a resolvent calculation gives exponential decay of the two variance matrices of the successive terms of its inverse series. A moment inequality transfers this decay to weights of fixed degree in the same mask. A separate calculation for each finite sum gives a bound independent of that degree. The order of these two estimates matters.

All comparisons are asymptotic. In the proof an event holds with overwhelming probability if its complement has probability $O_D(n^{-D})$ for each fixed $D>0$. Bounds $n^{s+o(1)}$ on such events mean $n^{s+\epsilon}$ for every fixed $\epsilon>0$ with overwhelming probability. All polynomial computations below have deterministic polynomial worst-case bounds for fixed degree.

\paragraph{A reusable estimate.}
Proposition~\ref{prop:weighted} may be useful on its own. Its inputs are $P=I-UU^\top$ and $Q=I-VV^\top$, where the $n\times k$ frames $U,V$ satisfy the first two bounds in \eqref{eq:si} and $k/n\to a\in(0,1)$, a Bernoulli mask whose erasure probability is a positive constant below $(1-a)^2$, and deterministic nonnegative weights that are at most $n^{-1+o(1)}$ and have bounded row and column sums. Its output is a bound on the two weighted variance matrices of each term of the series that interpolates the erased entries. Apart from an error $O(n^{-K})$, for any fixed $K$, the bound decays exponentially in the index of the term. The estimate makes no use of $S$ or of the nuclear norm. The sharper nuclear-norm threshold enters only through the fixed computations in \eqref{eq:distance}. Proposition~\ref{prop:variance}, which allows weights computed from the same mask, is restricted to the residuals constructed in Section~\ref{sec:paths}.
\section{Deterministic paths and approximate certificates}\label{sec:paths}
There are two types of labels, row and column, each with $n$ values. The algebra of deterministic factors has diagonal blocks in the spans of $I,P$ and $I,Q$, and cross blocks spanned by $S$ or $S^\top$. This follows from $PS=SQ=0$, $SS^\top=I-P$, $S^\top S=I-Q$. A word is a matrix product of compatible factors. A mark on an interval of the word multiplies each summand by the mask variable of the two end labels of that interval, of opposite types. We allow transposes, finite linear combinations, bounded scalar functions of a mark that are the same at every cell, and equality or distinctness restrictions between positions of the same type. In expectations we can also use independent auxiliary masks with iid entries of bounded fixed moments, multiplying by individual entries at further marks. Coefficients are bounded and all patterns are fixed. Matrix multiplication concatenates paths and a mask application marks their endpoints.

\begin{lemma}[Path estimates]\label{lem:paths}
For any fixed expressions as above the following statements hold.
\begin{enumerate}
\item In expectations of products of normalized traces, the contribution from each exact equality pattern differs by $n^{-1/2+o(1)}$ or less from the independent Haar-frame calculation with the same dimensions. This holds for both sampling models.
\item The expectation of an open path matrix is within $n^{-1/2+o(1)}$ in operator norm of the corresponding deterministic algebra with bounded coefficients.
\item For an independent Bernoulli mask at fixed density and a cross-type matrix $A$ built using only the mask,
\[
 \max_{ij}|A_{ij}|+
 \max_i\left|\sum_j A_{ij}^2-\E\av A^2\right|+
 \max_j\left|\sum_i A_{ij}^2-\E\av A^2\right|
 \le n^{-1/2+o(1)}
\]
with overwhelming probability.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix an exact partition of the positions, with equalities and all remaining disequalities within each type specified. The expected weight of the marks is constant on it, including when different intervals have identical endpoint pairs. Freeze this scalar before reducing the sum. Write $\delta=n^{-1/2+o(1)}\ge n^{-1/2}$ for a bound in \eqref{eq:si}. Permit an algebra edge plus an operator error $O(\delta)$. This class is closed under boundedly many products. The diagonal of a same-type edge as a diagonal matrix equals the normalized trace of its algebra part times $I$ up to such an error. Off-diagonal and cross entries are $O(\delta)$.

For a product of $s$ cycles normalized by $n^{-s}$ use the following reductions.
\begin{enumerate}
\item Adjacent equal positions contribute a diagonal that can be absorbed into the next edge. On a one-edge cycle shared with another cycle insert its diagonal at a remaining occurrence, retaining the factor $1/n$. On a private one-edge cycle sum the normalized trace and subtract each forbidden label by the shared operation.
\item Sum a class occurring once by multiplying its incident edges. Subtract once for each other class of its type the term imposing equality with that class. The product shortens the path and each subtraction reduces the class count.
\item When neither operation applies in a nonempty pattern, there are $v$ classes and $d\ge2v$ edges. Absolute summation costs at most $n^{v-s}(C\delta)^d\le n^{-s+o(1)}$.
\end{enumerate}
Induct on edges and then classes. Scalar normalized traces are kept exact until their remaining sums have been bounded. More precisely, the terminal small sums may be replaced by zero and each exact normalized trace by that of its algebra part at total cost $O(\delta)+n^{-1+o(1)}$, since a fixed pattern has a bounded number of reduction steps. The leading deterministic scalars depend only on the multiplication table and normalized traces of the algebra. Independent Haar frames satisfy \eqref{eq:si} with overwhelming probability at the scale $C_D\sqrt{\log n/n}$ by concentration of the squared projected norms on coordinate vectors and their normalized pairwise sums and differences, and sphere concentration for $S$ conditional on the first frame. Polynomial worst-case bounds dispose of exceptional frames.

For an open path, if the end labels agree use a rooted cycle, keeping the root unsummed. Its terminal bound is $n^{v-1}(C\delta)^{2v-1}$ unless only the root diagonal remains. This gives a scalar diagonal up to $O(n^{-1/2+o(1)})$. A zero-edge path is an identity. A single edge with distinct ends gives the edge, with the diagonal removed for like types. When a distinct end occurs only once, remove its edge by ordinary matrix multiplication with the shorter path, subtracting all assignments of that end to an existing class of its type. Each subtracted term now has fewer classes. The bounded operator norm of the removed edge preserves the error. The same rule applies at the other end. After internal reductions a terminal path with distinct ends has every class repeated and $d+1\ge2v$. Its entries are bounded by $n^{v-2}(C\delta)^d\le n^{-3/2+o(1)}$, as required.

For the third assertion apply the rooted calculation to $AA^\top$ or $A^\top A$. The means of the diagonal entries agree to $n^{-1/2+o(1)}$, hence agree with their average to this accuracy. In the variance use two cycles through the same root. The covariance of the mark weights is zero unless a marked cell is common to both cycles. They then share at least two classes of opposite types. Both persist throughout the reductions, since deleting a singleton or shortening adjacent repetitions cannot remove the last visit of either cycle to a shared class. The root occurs at least twice, giving $d\ge2v$ and a variance bound $n^{v-1}(C\delta)^d\le n^{-1+o(1)}$. For $\E A_{ij}^2$ keep both prescribed endpoints, of opposite types, in one cycle. Now $d\ge2(v-2)+2$ gives the same bound. This latter argument also works with independent finite-valued vertex colors and restrictions on those colors. Their mean weights depend only on the exact partition.

We record the moment upgrade used here and later. On a fixed finite product alphabet with independent coordinates and each positive single-site mass bounded below, for even $m\ge 4$ and degree $d$ in the number of distinct sites,
\begin{equation}\label{eq:hc}
 \|f\|_{L^m}\le C_m^{d/2}\|f\|_{L^2}.
\end{equation}
For a one-site centered function $Y$ with $\|Y\|_2=1$, the difference $\|t+Y\|_m^2-t^2$ is bounded above uniformly in real $t$ by expansion at infinity and compactness. Decompose in an orthonormal basis at the last site into a constant coefficient and centered coefficients, apply this one-site bound conditionally, then the triangle inequality in $L^{m/2}$. Each centered coefficient loses one degree. Induction gives \eqref{eq:hc} with $C_m\ge1$. Taking sufficiently high fixed moments and a union bound proves the assertion.
\end{proof}

\paragraph{\texorpdfstring{The finite computation inherited from \cite{MC}.}{The finite computation inherited from Kline.}}
For $D_c=\{Z:BZ=Z,\ \|Z\|\le c\}$ put $f(Z)=\av{M(S+Z)}^2/2$. Starting from zero iterate
\[
 Z_{j+1}=\clip_c\big(B[Z_j-M(S+Z_j)]\big)
\]
where $\clip_c$ caps singular values at $c$. Projection onto $D_c$ first applies $B$ and then the cap. The projected-gradient bound is
$0\le f(Z_j)-\min_{D_c} f\le c^2/(2j)$ for $j\ge1$ \cite[Lemma 3.5]{MC}.

We use two specific conclusions of \cite[Section 2.7 and Lemma 3.6]{MC}. In the independent Haar-frame coordinate model the minimum converges in probability to a constant, positive for $b<b_c$ and zero for $b>b_c$. For fixed $j$ the iterates and their pre-clip inputs can be approximated to any fixed accuracy in $\av{\cdot}$ with probability tending to one by finite linear combinations of the simple paths of \cite[Section 2]{MC}. Each path is distinct within types at every vertex, marked intervals are nested or edge-disjoint, and no interval is marked twice. All these approximants have compactly supported limiting singular laws with convergence of all fixed moments.

Here is why these conclusions transfer. Every trace test of the finite paths, including products of two trace tests for convergence in probability, transfers by Lemma~\ref{lem:paths}. The same applies to the squared errors of the finite linear, multiplication and mask rules on those paths. For clipping, approximate the odd extension by an odd polynomial on an interval strictly containing the limiting singular support. Higher moment convergence makes every fixed polynomial tail outside the interval negligible. The resulting products reduce back to finite simple paths by the same squared-error tests. Concretely, for a finite combination $X$ with squared singular law supported in the limit on $[0,K]$, choose $L^2>K$. For each fixed integer $m$, the contribution of singular values above $L$ to the normalized $2m$ moment tends to zero in probability. This follows by bounding it by $L^{-2h}$ times the $(2m+2h)$ moment and then letting $h$ increase. Thus for any fixed odd approximating polynomial the normalized squared error outside $[0,L]$ tends to zero. The squared distance between the resulting polynomial and its simple-path reduction is itself a finite trace test. On a singular value decomposition $X=U_X D_X V_X^\top$, the polynomial means $U_X g(D_X)V_X^\top$, a finite linear combination of $X(X^\top X)^j$. All the actual operations on the iterates are Lipschitz in $\av{\cdot}$, with the pre-clip linear part $B(I-M)$ contractive. Thus the finite approximations and the limiting objective values transfer by induction. Finally send $j$ to infinity. In particular
\begin{equation}\label{eq:distance}
 \min_{D_c} f \ \longrightarrow\ f_\infty(c,b)
\quad\text{in probability},\qquad
 f_\infty>0\ (b<b_c),\quad f_\infty=0\ (b>b_c).
\end{equation}
We have used no operator-norm approximation of the true iterates.

\subsection{A polynomial inside the operator ball}
For a matrix $X$ depending on the Bernoulli mask let $J_X$ have columns $\operatorname{vec}(X(M^{(i)})-X(M))$, where $M^{(i)}$ toggles bit $i$. All such derivative norms are between Euclidean spaces with Frobenius norms on matrix outputs.

We use the Gaussian estimate of Bandeira, Boedihardjo and van Handel \cite[Corollary 2.2 and Lemma 2.5]{BB}. For independent standard normals $\gamma_i$ and real matrices $A_i$ of size $n$ it gives
\begin{equation}\label{eq:bb}
 \E\left\|\sum_i\gamma_i A_i\right\|\le
 2\sigma+C\sqrt{\sigma v}\log^{3/4}(2n),
\end{equation}
where $\sigma^2$ is the maximum of $\|\sum A_i A_i^\top\|,\|\sum A_i^\top A_i\|$, and $v$ is the norm of the matrix with columns $\operatorname{vec}(A_i)$. A constant factor in the second term covers self-adjoint dilation. For independent centered bounded multipliers the same right side up to a constant follows by symmetrizing, contracting the resulting signed coefficients and using Jensen on independent absolute Gaussian values. This comparison also works for $L^m$ norms of the operator norm. The Gaussian $L^m$ norm is bounded by the expectation plus $C\sqrt m\,v$ by Gaussian concentration, since the Euclidean Lipschitz constant is at most $v$.

\begin{lemma}[Coloring]\label{lem:color}
Every fixed simple path $A$ in the preceding approximation has $\|A\|\le C_A$ and $\|J_A\|\le n^{-1/2+o(1)}$ with overwhelming probability.
\end{lemma}
\begin{proof}
Assign independently to each physical vertex a uniform color from the path positions of its type. Require at each position its own color. A simple assignment survives with the same fixed positive probability, while every repeated vertex is excluded. Thus the path equals a constant times the average of these colored evaluations. Empty paths are identities. Conditional on the colors each mark uses a separate rectangular block of independent mask variables. Indeed the color pair records both endpoints and marked intervals are distinct. Evaluate inside out, using diagonal color projections on the individual deterministic edges and ordinary multiplication between marks.

The input at every mark has maximum entry $n^{-1/2+o(1)}$ with overwhelming probability by the two-endpoint argument in Lemma~\ref{lem:paths}, including the vertex colors. Given the colors and inner blocks, multiplication by the next centered mask uses fresh independent bounded variables. In \eqref{eq:bb} its $\sigma$ is at most the input operator norm, and $v$ is at most the maximum entry. With $m=\lceil \log^2 n\rceil$ the moment comparison and Markov give a fixed operator bound with overwhelming probability if the input has a fixed bound and maximum entry at most $n^{-1/3}$. For the standardized Bernoulli marks the bound on the multipliers depends only on the initial erasure probability. A noncentered multiplier adds a bounded scalar multiple of the input. Induct up the fixed expression, taking products of the operator bounds at multiplication nodes.

Each colored expression is multilinear in the individual bits. Its differential in the mask, applied to a Euclidean unit vector of changes, has Frobenius norm $n^{-1/2+o(1)}$. In each product-rule term the changed mark costs at most its maximum input entry times the norm of the change. The subsequent products cost bounded operator norms and subsequent masks cost bounded entry multipliers. Toggling changes the columns of the differential only by signs. Both estimates pass through the color average by convexity. More explicitly, the conditional probability of a bad coloring given the mask is smaller than any prescribed inverse power with overwhelming probability, by Markov and the joint bounds. On bad colorings both quantities are at worst polynomial in $n$.
\end{proof}

\begin{proposition}[Approximate certificate]\label{prop:pilot}
Take Bernoulli erasures with fixed probability $p>0$, $1-p>b_{c_0}$ and $c'>c_0>0$. For each fixed $\eta>0$ there is a fixed finite linear combination $Z$ of the marked paths of Lemma~\ref{lem:paths}, such that $BZ=Z$ identically and $\|Z\|\le c'$ with probability tending to one. Its residual $r=M(S+Z)$ satisfies
\begin{equation}\label{eq:res}
 \E\av r^2\le\eta^2,\qquad
 \|r\|_{\max}+\|J_r\|\le n^{-1/2+o(1)}
\end{equation}
for all sufficiently large $n$, with overwhelming probability for the second bound. The largest row or column sum of $(\E r_{ij}^2)_{ij}$ is at most $\eta^2+o(1)$.
\end{proposition}
\begin{proof}
By \eqref{eq:distance} and the gradient bound, a fixed number of iterations capped at $c_0$ gives residual at most $\eta/4$ in $\av{\cdot}$ with probability tending to one. Approximate the last pre-clip input by a finite simple-path combination in $\av{\cdot}$ to accuracy $\eta/4$, projecting the approximation by $B$. By Lemma~\ref{lem:color} it has bounded operator norm with overwhelming probability. Approximate the last cap on this fixed interval by an odd polynomial with uniform error smaller than $\min(c'-c_0,\eta/4)$. Its output $Z$ is normal, has the required norm bound and gives $\av r\le3\eta/4$ with probability tending to one. Uniform integrability follows from the overwhelming norm bounds and polynomial worst case.

This construction stays in the path class. Multiplying on the left by $P$ and on the right by $Q$ adds deterministic edges. Each term in the final odd singular-value polynomial concatenates a fixed number of the projected paths or their transposes, keeping all within-factor restrictions. Equality of labels across factors is unrestricted except at the joined ends. Addition of $S$ and a final mark give the residual $r$. The maximum and line estimates now follow from Lemma~\ref{lem:paths}. For the toggles, if $X,Y$ are factors, the extra second-order difference in $XY$ has column map of norm at most $\sqrt n\|J_X\|\|J_Y\|$. Indeed duplicate a basis vector to its tensor square, apply $J_X\otimes J_Y$, then contract the common matrix index, of norm $\sqrt n$. The two linear terms cost $\|X\|\|J_Y\|+\|Y\|\|J_X\|$. This proves the required Jacobian estimate for the polynomial. The final mask contributes a contraction of $J_Z$ plus a diagonal matrix bounded by $\|S+Z\|_{\max}+\|J_Z\|$, which has the required size.
\end{proof}

\section{A weighted estimate for the inverse}\label{sec:inverse}
Identify cells with $N=n^2$ coordinates, in row order. Then $B=P\otimes Q$, $H=I-B$. Throughout this section $M$ has independent Bernoulli diagonal entries of fixed mean $0<p<(1-a)^2$. Write
\[
 s=1-a_n,\qquad q=s^2,\qquad \rho=1-q.
\]
These parameters use the actual ranks. There is no assumed rate of convergence of $a_n$. Both centered projections $B-qI$ and $H-\rho I$ have maximum entry at most $n^{-1/2+o(1)}$.

For a matrix on the cell space let $\pTr$ denote either unnormalized partial trace, so that for vectorized real $x,y$ with reshapes $X,Y$ one has $\pTr(xy^\top)=XY^\top$ or $X^\top Y$. This positive map has norm $n$. For a nonnegative cell vector $d$ let $L(d)$ be the largest row or column sum on reshaping. Define
\[
 F(z)=M(I-zHM)^{-1},\qquad A(z)=I+zHF(z),\qquad
 T_j=B M(HM)^j .
\]
In particular $BF(z)=\sum_{j\ge0}z^j T_j$ near zero. We need the following estimate for deterministic $d$.
\begin{proposition}\label{prop:weighted}
Let $U,V$ satisfy the first two bounds in \eqref{eq:si}, with $P,Q$ and $B=P\otimes Q$ as above, and let $M$ have independent Bernoulli diagonal entries of fixed mean $0<p<(1-a)^2$. Let $D=\Diag(d)$, $d\ge0$, $\|d\|_\infty\le n^{-1+o(1)}$, $L(d)=O(1)$. For some fixed $R_*>1$ and $\epsilon>0$, uniformly for $j\ge0$ and either partial trace,
\begin{equation}\label{eq:geom}
 \|\pTr\,\E T_j D T_j^\top\|\le
 C R_*^{-2j}\big(L(d)+n^{-\epsilon}\big)+O_K(n^{-K})
\end{equation}
for every fixed $K$. Constants in the main term depend only on $p$ and the limiting rank fraction.
\end{proposition}

\subsection{The gap and the scalar functions}
There is a fixed $g>0$ for which
\begin{equation}\label{eq:gap}
 \mathcal G=\{\|MHM\|\le1-g\}
\end{equation}
holds with overwhelming probability. We obtain this probability strength from the statement of Blanchi \cite[Theorem 1.1]{Bl} by taking a direct sum. Fix $p'$ strictly between $p$ and $q_\infty=(1-a)^2$ and choose
\[
 0<g<\left(\sqrt{q_\infty(1-p')}-\sqrt{p'(1-q_\infty)}\right)^2 .
\]
For any fixed $D>0$ take $m=\lceil n^D\rceil$ copies of $B$ in a block diagonal projection of order $mN$. Its rank fraction is still $q$ and its centered maximum entry is $n^{-1/2+o(1)}=o((\log(mN))^{-2})$. By the cited theorem the compression to a uniform subset of $\lfloor p'mN\rfloor$ cells has no zero eigenvalue and smallest eigenvalue above $g$ with probability tending to one. A Bernoulli subset with parameter $p$ is contained in such a set with high probability under a common uniform ordering. Thus by interlacing all the independent Bernoulli block compressions satisfy the gap with high probability. If one block fails with probability $\pi_n$, we have $(1-\pi_n)^m\to1$, giving $\pi_n=o(n^{-D})$. This proves \eqref{eq:gap}, with the empty compression counted as good.

In expectations involving resolvents outside the unit disk set the resolvent expressions to zero on $\mathcal G^c$. On $\mathcal G$, $F$ is the zero-padded inverse of $I-zMHM$ on the selected cells. Thus $F,A$ are uniformly bounded in a disk of radius strictly greater than one.

Use the branch at zero of
\begin{equation}\label{eq:u}
 u=z\big(p+(1-p)\rho u\big)(1+qu),\qquad
 \lambda=p+(1-p)\rho u,\quad \ell=\frac{\lambda}{p(1-\rho u)}.
\end{equation}
At $z=1$ the smaller fixed point is $u_1=p/[q(1-p)]$, the other being $1/\rho$. The derivative of the right side there is strictly below one at the smaller root, uniformly for large $n$. Iteration from zero has nonnegative coefficients and remains bounded at $1+\delta$ for some fixed $\delta>0$, by the continued smaller positive root. Consequently $|u(z)|\le u(|z|)$ in that disk. Shrink the disk as necessary. The identities
\begin{align}
 \lambda&=\frac{p\ell}{1-p+p\ell},&
 h&=\rho(1+qu),& \ell&=(1-zh)^{-1},\label{eq:scalar}\\
 f&=\lambda(I-z\lambda H)^{-1}=p\ell[I+u(H-\rho I)],&
 h(1-p+p\ell)&=\frac{\rho}{1-z\lambda}\nonumber
\end{align}
follow by substitution. The denominators and $\ell$ are bounded away from zero. In particular $\lambda=0$ would imply $u=0$ and then $\lambda=p$. On a fixed closed disk of radius $R>1$, common to the gap and these formulas, we have
\begin{equation}\label{eq:contraction}
 (1-p)(1+|u|^2 q\rho)\le 1-\delta_0
\end{equation}
for some $\delta_0>0$. At radius one the difference from one is at least $p(q-p)/[q(1-p)]$.

\subsection{Entry control}
For a bit $i$ let superscripts $0,1$ denote its forced states with the other bits unchanged. Put $a_i=A^0_{i:}$, a row vector, and $\ell_i=F^1_{ii}$. The rank-one inverse formula gives
\begin{equation}\label{eq:rank}
 F^1-F^0=\ell_i a_i^\top a_i,\qquad A^1_{i:}=F^1_{i:}=\ell_i a_i,\qquad (a_i)_i=1 .
\end{equation}
For example, in the coordinate order with $i$ last in the augmented set, the added row and column of $I-zMHM$ have off-diagonal part $-zH_{iJ}$ and its transpose, with $J$ the old set. The Schur complement is $1-zH_{ii}-z^2 H_{iJ}F^0_{JJ}H_{Ji}$. The block inverse has difference equal to its reciprocal times the outer product of the row with entries $zH_{iJ}F^0_{JJ}$ on $J$ and $1$ at $i$. This is exactly \eqref{eq:rank} after zero padding. Transposes in analytic identities have no conjugation. In particular $\ell_i^{-1}=1-z(H+zHF^0H)_{ii}$. On the simultaneous gap event these factors and their inverses are bounded. Forcing or toggling any fixed number of bits costs at most a fixed probability ratio for each pattern. Polynomially many such events may be required simultaneously.

\begin{lemma}\label{lem:entry}
For some $\delta>0$ and $1<R_*<R$, uniformly on $|z|\le R_*$ with failure probability $O(n^{-30})$,
\[
 \max_i|\ell_i-\ell|+\max_{i\ne j}(|F_{ij}|+|A_{ij}|)\le n^{-\delta}.
\]
The conclusion holds simultaneously for all masks within Hamming distance two.
\end{lemma}
\begin{proof}
First take $|z|$ small with no exceptional masks. Put $K=(I-zHM)^{-1}H=H+zHFH$ and $h_i=K^0_{ii}$. Then $A=I+zKM$, $\ell_i=(1-zh_i)^{-1}$ and
$K^1_{i:}=\ell_i K^0_{i:}$. Toggling $l$ changes $K_{ij}$ by a term bounded by $C|z||K_{il}K_{lj}|$, using the current matrix on the right in either state.

Here are details of the moment argument. For even $m\ge4$ and complex scalar $X$ on the cube use
\begin{equation}\label{eq:lp}
 \E|X-\E X|^m\le C_m\E\left(\sum_l|\Delta_l X|^2\right)^{m/2},
\end{equation}
where $\Delta_l$ toggles bit $l$. For completeness, tensorized variance gives the case $m=2$. For centered $X$ apply it to $|X|^{m/2}$. The squared difference is bounded by $C_m|\Delta_l X|^2(|X|^{m-2}+|X^{(l)}|^{m-2})$. Exchange the bit at bounded probability cost and apply H\"older. With $A_0=\|X\|_m$ and $B_0=\|(\sum|\Delta_lX|^2)^{1/2}\|_m$ this gives $A_0^m\le\|X\|_{m/2}^m+C_m B_0^2 A_0^{m-2}$. Interpolate between $2$ and $m$ and use the variance bound to obtain \eqref{eq:lp}.

Write
\[
 X_m^m=\sum_{i\ne j}\E|K_{ij}|^m,\qquad
 Y_m^m=\sum_i\E|h_i-h|^m,\qquad
 d_m=n^{-1/2+o(1)}N^{2/m},
\]
taking in $d_m$ an upper bound for the centered entry size times $N^{2/m}$. By \eqref{eq:lp},
\begin{equation}\label{eq:fluct}
 \left(\sum_{i\ne j}\E|K_{ij}-\E K_{ij}|^m\right)^{1/m}
 +\left(\sum_i\E|h_i-\E h_i|^m\right)^{1/m}
 \le C_m |z| X_m .
\end{equation}
Indeed for $i\ne j$ separate $l=i$ and bound
$(\sum_{l\ne i}|K_{il}K_{lj}|^2)^{m/2}\le C_m\sum_{l\ne i}|K_{il}|^m|K_{lj}|^2$
by weighted Jensen and the column square bound. The $l=i$ term contributes at most $C_m|K_{ij}|^m$. Sum over $j$ using the row square bound. For $h_i$ the toggle $l=i$ is absent, and the same argument with $j=i$ and conditioning $M_i=0$ applies.

For the means, use $\|\cdot\|_{S_m}$ for the unnormalized Schatten norm. Conditioning each row on its own bit gives
\[
 \E[(M-\lambda I)K]_{i:}=
 p(1-\lambda)\E[(\ell_i-\ell)K^0_{i:}].
\]
Stacking the rows $K^0_{i:}$ of the different forced matrices gives a bounded operator, since each is the current row scaled by $1$ or $1/\ell_i$. The ideal property and Jensen give a Schatten bound $C|z|Y_m$ on this mean. Indeed $\|\Diag(v)X\|_{S_m}\le\|v\|_{\ell_m}\|X\|$, and $|\ell_i-\ell|\le C|z||h_i-h|$. Thus $K=H+zHMK$ yields
\[
 \left\|\E K-\frac{H}{1-z\lambda}\right\|_{S_m}
 \le C|z|^2 Y_m.
\]
The entry $\ell_m$ norm is bounded by the Schatten norm for $m\ge2$, by applying convexity to the column lengths. The diagonal of $\E K$ equals $\E[h_i(1-p+p\ell_i)]$. Subtract $h(1-p+p\ell)$, use \eqref{eq:scalar}, and bound the contribution of $\ell_i-\ell$ by $C|z|Y_m$ in $\ell_m$. In detail, with $m_0=1-p+p\ell$,
\[
 m_0(\E h_i-h)=(\E K)_{ii}-\frac{\rho}{1-z\lambda}
                       -p\E[h_i(\ell_i-\ell)] .
\]
The first difference has vector $\ell_m$ norm at most $C d_m+C|z|^2 Y_m$. The off-diagonal entries of $\E K$ satisfy the same norm bound. Together with \eqref{eq:fluct} this gives
\[
 X_m+Y_m\le C_m d_m+C_m |z|(X_m+Y_m).
\]
Fix $m=256$ and then a small fixed circle where the last term is absorbed. Markov at $n^{-1/4}$ costs at most $n^{-m/4+4+o(1)}$. Use $O(n^2)$ equally spaced nodes and all masks within two toggles, at cost $O(n^6)$. Derivatives are bounded on this circle. The relations $F=M+zMKM$, $A=I+zKM$ and \eqref{eq:scalar} give the desired initial control there. Use the gap for masks within three toggles so that every forced state is covered. On this event all the indicated analytic functions are bounded on the disk of radius $R$. The three-circles theorem applied entrywise to the differences gives a fixed power saving on any fixed intermediate circle of radius $R_*\in(1,R)$, and hence inside it.
\end{proof}

\subsection{The deterministic second moment}\label{sec:second}
Fix $|z|=R_*$. All bounds are uniform on this circle. We use $O_\op(n^{-\delta})$ for operator errors and may decrease the fixed positive exponent $\delta$ between estimates. Put $Y=FDF^*$, $y=\diag(\E Y)$. Here $\diag$ extracts a vector and $\Diag$ builds a diagonal matrix. We claim
\begin{equation}\label{eq:Y}
 \E F=f+O_\op(n^{-\delta}),\qquad
 \E Y=f D f^*+\frac{1-p}{p^2|\ell|^2}\,f\Diag(y) f^*
            +O_\op(n^{-1-\delta}).
\end{equation}
We give details because summing entrywise errors here could lose a factor of $N$.

In the following conditional row computations one can discard failures of Lemma~\ref{lem:entry} or of the simultaneous gap at a cost $O_\op(n^{-10})$. More precisely, restrict a forced pair to the event that both masks have the gap and the stated bounds, setting both rows to zero otherwise. Each marginal differs in expectation by at most $O(n^{-30})$ in row norm from its original bounded expression, and the stacked error costs at most $\sqrt N$ times this. For comparisons involving several stacks use the common good event, with the same negligible cost. On that event the stack of $a_i$ is a bounded diagonal rescaling of $A$. The stack of $a_i D (F^0)^*$ has norm $O(\|D\|)$, since replacing $F^0$ by the current $F$ changes those rows only by bounded multiples of $\|D\|$ times $\bar a_i$ by \eqref{eq:rank}.

As $F=MA$, conditioning gives
$\E(F-\lambda A)_{i:}=p(1-\lambda)\E[(\ell_i-\ell)a_i]$
up to the discarded error. Hence $\E F-\lambda(I+zH\E F)=O_\op(n^{-\delta})$, proving the first formula.
For the second, \eqref{eq:rank} yields
\[
 Y^1_{i:}=\ell_i a_i D(F^0)^*+Y^1_{ii}\bar a_i,\qquad
 Y^1_{ii}=|\ell_i|^2 a_i D a_i^* .
\]
At an absent bit the $i$th row of $A D F^*$ is $a_iD(F^0)^*$. Subtracting $\lambda A D F^*$ costs only $O_\op(n^{-1-\delta})$ on the first term after averaging, because $p(1-\lambda)\ell=(1-p)\lambda$. Thus
\begin{equation}\label{eq:firstrow}
 \E(Y-\lambda ADF^*)_{i:}
 =p(1-\lambda)\E[Y^1_{ii}\bar a_i]+\text{error}_{i:}.
\end{equation}

To factor the product, we show uniformly in $i$ that
$\operatorname{Var}(Y^1_{ii})\le n^{-2-2\delta}$, possibly with smaller $\delta$. Keep $i$ present and toggle $j\ne i$. Then
$\Delta_j F=c_j A_{j:}^\top A_{j:}$ with $|c_j|\le C$ by \eqref{eq:rank}. Hence
\[
 |\Delta_j Y_{ii}|\le C|A_{ji}|\, |(A D F^*)_{ji}|
     +C\|D\||A_{ji}|^2 .
\]
Squaring and summing uses the off-diagonal maximum from Lemma~\ref{lem:entry} and bounded column norms of $A$ and $ADF^*/\|D\|$ when $D\ne0$. On failures use $O(N\|D\|^2)$ for the truncated resolvents. Tensorized variance proves the estimate. For unit $x,v$, Cauchy--Schwarz bounds the centered part of the expected stack tested against them by
\[
 \left(\sum_i|x_i|^2\operatorname{Var}(Y^1_{ii})\right)^{1/2}
 \left(\E\sum_i |\bar a_i v|^2\right)^{1/2}=O(n^{-1-\delta}).
\]
Here the $a_i$ may be set to zero for invalid pairs, and the bounded stack estimate holds in mean square as well. Now $\E Y^1_{ii}=y_i/p$ and the stack of $\E a_i$ is $f/(p\ell)+O_\op(n^{-\delta})$ by the first formula. Substitute into \eqref{eq:firstrow} and use $ADF^*=DF^*+zHY$. At matrix level the resulting equation is
\[
 (I-z\lambda H)\E Y=
 \lambda D f^*+\frac{1-\lambda}{p\bar\ell}\Diag(y)\overline f
      +O_\op(n^{-1-\delta}).
\]
Left multiplication by $(I-z\lambda H)^{-1}$ gives \eqref{eq:Y}, since $f$ is symmetric and $(1-\lambda)/(p\bar\ell\lambda)=(1-p)/(p^2|\ell|^2)$.

\begin{proof}[Proof of Proposition~\ref{prop:weighted}]
For vectors define $L(v)$ using absolute values. The equation concerns the nonnegative vector $y$. On taking diagonals in \eqref{eq:Y} the linear map acting on $y$ has nonnegative matrix
\[
 (1-p)\big|I+u(H-\rho I)\big|^{\circ 2}
 =(1-p)\left[(1-|u|^2q^2)I+
 |u|^2 (P^{\circ 2}\otimes Q^{\circ 2})+D_0\right],
\]
where squares on the left are squared entry magnitudes, and $D_0$ is diagonal of norm $O(n^{-1/2+o(1)})$. The row and column sums of $P^{\circ2},Q^{\circ2}$ are respectively the diagonals of $P,Q$, uniformly $s+O(n^{-1/2+o(1)})$. The scalar coefficient of $I$ may be negative. We therefore evaluate the diagonal equation on a maximizing line \emph{before} taking absolute values.

For a fixed row $i$, the sum over output columns of the tensor term is at most
$(s+o(1))\sum_k P_{ik}^2\sum_l y_{kl}$.
At an input row attaining $L(y)$, the identity contributes exactly $(1-|u|^2q^2)L(y)$ and the tensor term contributes at most $|u|^2(q+o(1))L(y)$. The same computation holds at a maximizing column. The source from $d$ costs $C L(d)$ by absolute values, and the operator error costs at most $n^{-\delta}$ on each line. It follows that
\[
 L(y)\le C L(d)+(1-p)(1+|u|^2 q\rho+o(1))L(y)+O(n^{-\delta}).
\]
By \eqref{eq:contraction} this gives $L(y)\le C L(d)+O(n^{-\delta})$. Since $Bf=\lambda B$, compressing \eqref{eq:Y} by $B$ leaves only terms of the form $B\Diag(v)B$ and a small error. For $v\ge0$, the first partial trace of this term is
$P\Diag((\sum_j Q_{jj}v_{ij})_i)P$ and has norm at most $L(v)$, and similarly for the other one. Thus $\|\pTr B\,\E Y B\|\le C L(d)+O(n^{-\delta})$.

Average over the circle $z=R_*e^{it}$. In particular, writing $d\nu=dt/(2\pi)$, we have \[\int\pTr B\,\E Y B\,d\nu=\sum_{j\ge0}R_*^{2j}\pTr\,\E[\mathbf1_{\mathcal G}T_jDT_j^\top].\] On $\mathcal G$, orthogonality of powers on the circle gives a sum of positive matrices with terms $R_*^{2j}\pTr T_jDT_j^\top$. This is valid by uniform norm convergence there. Outside $\mathcal G$, $\|T_j\|\le1$ for every $j$, so that restoring each individual coefficient costs $O_K(n^{-K})$ for every fixed $K$. This proves \eqref{eq:geom}.
\end{proof}

\section{Weights computed from the same erasures}\label{sec:weights}
We now pass from deterministic weights to the actual residual from Proposition~\ref{prop:pilot}. Use the same Bernoulli mask of fixed mean $0<p<(1-a)^2$ and let
\[
 T_{\rm inv}=BF(1)\mathbf1_{\mathcal G},\qquad
 D_r=\Diag((r_i^2)_i),\qquad W=\pTr(T_{\rm inv} D_r T_{\rm inv}^\top).
\]
The index $i$ runs over cells and we use zero on the exceptional event. We prove the following assertion for each partial trace.

\begin{proposition}\label{prop:variance}
For every fixed marked-path pilot $Z$ constructed in the proof of Proposition~\ref{prop:pilot},
\[
 \|W\|\le C\eta^2+o_{\PP}(1)
\]
where $C$ depends only on $p$ and $a$, independently of the degree and coefficients of the pilot.
\end{proposition}

\paragraph{Scope of the assertion.}
The representation in Section~\ref{sec:paths} is a hypothesis here. In particular the deterministic matrix factors are taken from the algebra generated by $I,P,Q,S,S^\top$ with bounded scalar coefficients. General coordinate-dependent polynomial coefficients are excluded. This restriction enters the finite-sum calculation below, where the expectation must be asymptotically scalar on the normal row or column space. Bounds on the residual and its changes alone do not justify that inference.

\subsection{The expectation}
For a random cell operator $L$ define
\[
 \mathcal V(L)=\|\pTr\,\E L D_r L^\top\|^{1/2}.
\]
For the first trace this is the supremum over unit $x$ of
$(\E\sum_i r_i^2\|X_i^\top x\|^2)^{1/2}$, where $X_i$ reshapes column $i$ of $L$. The other trace uses $X_i x$. In particular it satisfies the triangle inequality.

First fix $J$ and set $L_J=\sum_{j=0}^{J-1}T_j$. For independent standardized signs $\gamma_i$ independent of the mask, let $Y_J$ reshape $L_J(r\circ\gamma)$. Its second moment $\E Y_JY_J^\top$ is the expected first partial trace for $L_J$. This matrix is within $o(1)$ in operator norm of a bounded linear combination of $I,P$ by Lemma~\ref{lem:paths}(2). Indeed $\gamma$ gives another mark on the endpoints of the residual and each multiplication by $H$ means subtracting the product with $P,Q$. Every summand is thus an ordinary marked path. Since $B L_J=L_J$, compression by $P$ shows the mean is a scalar multiple of $P$ up to $o(1)$ in operator norm. By the gap and the geometric series,
\[
 \E\av{Y_J}^2\le g^{-2}\E\av r^2+o(1)\le g^{-2}\eta^2+o(1).
\]
Off the gap use $\|L_J\|\le J$ and the polynomial bound on $r$. The scalar is determined by the trace, and $\tr P=ns$. The column case uses $Q$. Hence for each fixed $J$
\begin{equation}\label{eq:head}
 \limsup_n\mathcal V(L_J)\le \eta/(g\sqrt{1-a}).
\end{equation}
The coefficient of $\eta$ in this bound does not depend on $J$ or on the pilot. In particular it would be insufficient to bound the finite sum by a constant that grew with its length.

To estimate the rest put $d_i=\E r_i^2$. The hypotheses of Proposition~\ref{prop:weighted} hold by \eqref{eq:res} and the polynomial worst-case bounds. For a coordinate $X$ of $X_i^\top x$ or $X_i x$ formed using $T_j$, the degree in the mask is at most $j+1$. For any fixed $\epsilon>0$ we have
\begin{equation}\label{eq:holder}
 \E r_i^2 X^2\le C_{\epsilon,r}(1+\epsilon)^{2j}\,d_i\,\E X^2 .
\end{equation}
Indeed take H\"older exponents $m$ and $m/(m-1)$ with $m$ a large fixed integer. The $2m$ norm of $r_i$ is at most a fixed multiple of its second norm by \eqref{eq:hc}. Interpolating for $X$ between the second and fourth norms costs $C_4^{(j+1)/m}$ in norm. Choose $m$ large enough. No independence between $X$ and $r_i$ is used.

Take $1+\epsilon<R_*$. After summing \eqref{eq:holder}, Proposition~\ref{prop:weighted} gives for $0\le j\le C_0\log n$
\[
 \mathcal V(T_j)\le C_r\big((1+\epsilon)/R_*\big)^j+O(n^{-2}),
\]
where the failure power in \eqref{eq:geom} is chosen after $C_0$. On $\mathcal G$ the tail past $C_0\log n$ has operator norm at most $g^{-1}(1-g)^{\lfloor C_0\log n\rfloor}$. Its cost in $\mathcal V$ is bounded by this number times $(\E\|r\|_F^2)^{1/2}$, which tends to zero for sufficiently large $C_0$. Restoring the finite sum on the bad event costs $o(1)$ by its logarithmic length and the overwhelming gap. Thus
\[
 \lim_{J\to\infty}\limsup_n\mathcal V(T_{\rm inv}-L_J)=0
\]
for each fixed pilot. Combining this with \eqref{eq:head} bounds $\limsup_n\|\E W\|$ by $\eta^2/(g^2(1-a))$. In particular the constants depending on the degree in \eqref{eq:holder} have disappeared.

\subsection{Concentration of the partial traces}
Here write $L=T_{\rm inv}$, $D=D_r$ and $D_j=D_r(M^{(j)})$. All estimates in the next calculation hold with overwhelming probability, simultaneously for the original mask and its one-bit neighbors. On the exceptional set the matrices are polynomially bounded because the inverse is truncated on gap failure. We will show
\begin{equation}\label{eq:diff}
 \left\|\sum_j(\Delta_j W)^2\right\|\le n^{-1+o(1)} .
\end{equation}

The column matrix $J$ of changes in the vector of squared residuals satisfies
\[
 J=2\Diag(r)J_r+J_r\circ J_r,\qquad \|J\|\le n^{-1+o(1)}.
\]
Here $\circ$ denotes entrywise multiplication. We use $\|C\circ D'\|\le\|C\|\|D'\|$ by compressing the tensor product to equal indices. Also $\|D\|,\max_j\|D_j\|\le n^{-1+o(1)}$.

Write $L_i$ for the reshape of column $i$ of $L$ and take the first trace. For the effect of changing $D$ with $L$ fixed put $C_i=L_iL_i^\top$. Then
\[
 \sum_j\left(\sum_i J_{ij} C_i\right)^2
 \preceq\|J\|^2\sum_i C_i^2
 \preceq\|J\|^2\|L\|^2\sum_i C_i.
\]
The first inequality follows by applying $J^\top$ to the list of vectors $C_i x$ for each test vector $x$. Since $\|\sum C_i\|\le n\|L\|^2$, this has the required bound.

It remains to change $L$ with $D_j$ fixed. From \eqref{eq:rank} at $z=1$,
\[
 \Delta_j L=u_j v_j^\top,\qquad
 \|[u_j]_j\|+\|[v_j]_j\|=O(1),
\]
where brackets assemble vectors as columns. Indeed take $v_j=A_{j:}^\top$ and $u_j$ the corresponding $Bv_j$ times $\ell_j$ or $-1/\ell_j$ according to the state. The cell operator inside the partial trace changes by
\[
 u_j w_j^\top+w_j u_j^\top+\beta_j u_j u_j^\top,
 \quad w_j=L D_j v_j,\quad \beta_j=v_j^\top D_j v_j .
\]
We have $\max_j|\beta_j|\le n^{-1+o(1)}$ and
\[
 \|[w_j]_j\|
 =\|L(D[v_j]_j+J\circ[v_j]_j)\|\le n^{-1+o(1)}.
\]
For any column family $[x_j]_j$ of norm $h$ with reshapes $X_j$,
$\max_j\|X_j\|_F\le h$ and both $\sum X_jX_j^\top$ and $\sum X_j^\top X_j$ have norm at most $nh^2$. Hence for two such families of norms $h,k$, the sums of either orientation of the squares $D'_j(D'_j)^\top$ or $(D'_j)^\top D'_j$, for $D'_j=X_jY_j^\top$, have norm at most $nh^2k^2$. Apply this to the three terms above, absorbing $\beta_j$ into one family. The square of a sum is bounded in quadratic form by the number of terms times the sum of their squared lengths. This proves \eqref{eq:diff}, also after interchanging the two traces.

Finally let $Z_0=W-\E W$, $K_0=\sum(\Delta_j W)^2$. Tensorized variance on $Z_0 x$ gives $\|\E Z_0^2\|\le C\|\E K_0\|\le n^{-1+o(1)}$. Applied entrywise to $Z_0^2$ it gives
\[
 \E\tr Z_0^4\le\tr(\E Z_0^2)^2+
 C\E\left[\tr Z_0^2 K_0+\tr K_0^2\right].
\]
Indeed the difference of the square is $Z_0\Delta+\Delta Z_0+\Delta^2$, and $\sum\tr\Delta^4\le\tr K_0^2$. Also $\tr Z_0^2 K_0\le\|K_0\|\tr Z_0^2$ and $\tr K_0^2\le n\|K_0\|^2$. Since $\E\tr Z_0^2\le n^{o(1)}$, \eqref{eq:diff} and polynomial exceptional bounds make the right hand side $n^{-1+o(1)}$. Thus $\|Z_0\|\to0$ in probability, proving Proposition~\ref{prop:variance}.

\section{From approximate feasibility to exact recovery}\label{sec:close}
Fix $c>0$ and $b>b_c(a)$. Choose $0<c_0<c'<c$ and $b_0<b$ with $b_0>b_{c_0}(a)$ by continuity. Put $p=1-b_0$, so $0<p<(1-a)^2$. Use a Bernoulli mask of initial erasures of probability $p$ and the marked-path pilot $Z$ constructed in the proof of Proposition~\ref{prop:pilot}. Choose $\theta\in(0,1)$ with $1-b<\theta p<p$. Independently retain each initial erasure with probability $\theta$, using Bernoulli indicators $\tau_i$.

On $\mathcal G$, the map $L=T_{\rm inv}$ is a right inverse on the initial erasures with normal range. Indeed $BL=L$ and $ML=MBM(I-MHM)^{-1}M=M$. Write $L_i$ for its reshaped columns and set
\[
 \Delta=-\sum_i\frac{\tau_i-\theta}{1-\theta}\,r_i L_i .
\]
This is normal. On each retained erasure it equals $-r_i$, giving exact cancellation. The design of $Z$ and $L$ can depend on the whole initial mask.

Condition on that mask. For the coefficients $r_i L_i$ the two Gaussian variance matrices are precisely the two $W$ of Proposition~\ref{prop:variance}. The vectorized coefficient norm is at most $\|L\|\|r\|_{\max}\le Cn^{-1/2+o(1)}$ with overwhelming probability. By \eqref{eq:bb} and the bounded multiplier comparison,
\[
 \E_\tau\|\Delta\|\le C_{p,a,\theta}\eta+o_{\PP}(1).
\]
For each fixed $\eta$, the probability that the retained mask has no normal certificate of norm strictly below $c$ has limit superior at most $C_{p,a,\theta}\eta/(c-c')$. To see this, restrict to the gap and pilot events and to conditional expectations at most the displayed main term plus an arbitrary fixed tolerance. Use conditional Markov and then send the tolerance to zero. The nonexistence event depends only on the final mask and the fixed target. Its law is independent of $\eta$, so sending $\eta$ to zero proves existence with probability tending to one.

The retained erasures have independent probability $\theta p$. Couple by a uniform ordering so that they contain the requested erasures with probability tending to one, for either sampling rule. A certificate works on every smaller set as well. This proves $\mc<c$ with high probability above $b_c$. Below $b_c$, \eqref{eq:distance} and compactness give $\mc>c$ with high probability. The function $c\mapsto b_c$ decreases continuously and strictly from $1$ to $a(2-a)$ by \eqref{eq:curve}: the minimizing $t$ is positive for $c>0$, stays bounded on compact parameter intervals, and tends to zero as $c\downarrow0$. Testing $t=2$ handles $c\to\infty$. Bracketing by fixed $c$ proves Theorem~\ref{th:cert}.

For clarity, the subgradients of the nuclear norm at $X$ are $S+D_1$. This follows from duality with the operator ball, since a maximizing contraction acts as the prescribed isometry on every positive singular direction. Its cross blocks vanish. Thus the directional derivative at $X$ in direction $Y$ equals
$\langle S,Y\rangle+\|BY\|_*$. If $\mc>1$, projecting zero onto the compact convex set $M(S+D_1)$ gives a nonzero nearest point $w$. The feasible direction $-w$ has derivative at most $-\|w\|_F^2$. If $\mc<1$, take a certificate $Z$ of norm below one. For every feasible direction $MY=Y$, the derivative is at least
$(1-\|Z\|)\|BY\|_*$. On the gap event inherited from the initial mask, $\|BY\|_F^2\ge g\|Y\|_F^2$ for these directions. This proves uniqueness and Theorem~\ref{th:main}.

\paragraph{What the argument uses.}
The interpolation estimates apply at every fixed positive distance above the dimension count. The value of the sharper nuclear-norm threshold enters through the fixed computations in \eqref{eq:distance}. The auxiliary masks, inverse and target-dependent polynomial are used to prove existence of a certificate. The minimization itself requires none of them.

\appendix
\section{An explicit half-rank example}\label{app:example}
Take even $t\ge2$, $m=2^{2t}$, $n=2m$, $k=m$. Index a normalized Walsh matrix $W$ by pairs of $t$-bit vectors. For binary $t\times t$ matrices $D$ set
\[
 A_D=W\Diag\big((-1)^{x^\top D y}\big)_{x,y},\qquad A_\infty=I_m .
\]
Take $D=0,I_t,C$, with $C$ block diagonal with repeated blocks
$\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$. The difference of any two finite indices is invertible over $\mathbb F_2$. Thus $A_D A_{D'}^\top$ has every entry of magnitude $1/\sqrt m$ for distinct indices. For finite indices, summing first over $y$ in the Walsh sum forces a unique $x$. The identity case is immediate.

Define $U$ by vertically stacking $A_\infty,A_0$ and dividing by $\sqrt2$, and define $V$ in the same way from $A_{I_t},A_C$. These are orthonormal frames. Their centered projections have zero diagonal blocks and off-diagonal entries of magnitude $1/(2\sqrt m)$ in the other blocks. The entries of $UV^\top$ all have that same magnitude. The estimator receives no information about these bases. The supply of fixed examples is independent of the choice of positive singular values.

\section*{Formal verification}
The release repository contains a Lean~4 formalization with Mathlib of several deterministic steps of the proof (directory \texttt{lean/}). It proves that $X$ is a minimizer exactly when $\mc\le1$, and that $X$ is the unique minimizer when $\mc<1$ and there is a gap on the erased entries. It proves the algebra by which Section~\ref{sec:close} corrects an approximate certificate, and that the corrected certificate has norm below $c$ when the correction is small enough. That the correction is this small is not formalized. It proves the bounds of Proposition~\ref{prop:weighted}, assuming the second formula of~\eqref{eq:Y} and that the gap~\eqref{eq:gap} fails with probability $O_K(n^{-K})$. It also proves the formulas \eqref{eq:scalar}--\eqref{eq:rank}, with $u$ the root of~\eqref{eq:u} of smallest modulus, and the strong incoherence of the matrices in Appendix~\ref{app:example}. That this root is the branch at zero is not formalized. The error estimates behind~\eqref{eq:Y}, the probability of the gap and every statement that holds with probability tending to one are not formalized. The repository's README states the coverage result by result and credits earlier formalizations.

\section*{Role of AI}
AI assisted the derivations, the computer verification, the literature search and the exposition under the author's direction. Process-separated AI reviews checked the proofs and certificates; they are not independent expert peer review, and no independent human expert has examined the proofs. The release repository records the sources, the reviews and their dispositions.

\section*{Release history}
Version 1.0.0 was released publicly at {\def\UrlBreaks{\do\/\do-}\url{https://github.com/jeff-kline/deterministic-matrix-completion}} on December 25, 2026, at 15:00 UTC, and its DOI, \href{https://doi.org/10.5281/zenodo.25633180}{doi:10.5281/zenodo.25633180}, was registered the same minute. It contains every result stated here; this copy differs from it only in the version line, the release dates and this section.

\end{document}